\documentclass[11pt,twoside]{article}
\usepackage{amssymb,amsmath,amsfonts,amsthm,mathrsfs,microtype,xcolor}
\definecolor{brblue}{RGB}{23,49,150}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=brblue,citecolor=brblue,urlcolor=brblue]{hyperref}
\hypersetup{pdftitle={A Weak-Type Criterion for Almost Everywhere Convergence of Spherical Fourier Integrals},pdfauthor={Jiecheng Chen, Dashan Fan, Shengrui Lin, Ziyao Liu}}
\allowdisplaybreaks[2]\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}

\newcommand{\wh}{\widehat}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\D}{\mathcal D}

\newcommand{\cF}{\mathcal F}

\newcommand{\cH}{\mathcal H}

\newcommand{\N}{\mathbb N}

\begin{document}
\baselineskip=15pt
\arraycolsep=2pt
\title{\bfseries\Large The Lusin Conjecture on \(\mathbb{R}^n\) and a Weak-Type Criterion}
\newcommand{\authorblock}{%
 \begin{minipage}{\textwidth}\centering
 {\large\bfseries
 Jiecheng Chen\textsuperscript{1}\quad
 Dashan Fan\textsuperscript{1,2}\quad
 Shengrui Lin\textsuperscript{1,\ensuremath{\ast}}\quad
 Ziyao Liu\textsuperscript{3}\par}
 \vspace{0.8em}\small
 \textsuperscript{1}\,School of Mathematical Sciences,
 Zhejiang Normal University, Jinhua 321004, China\par
 \vspace{0.25em}
 \textsuperscript{2}\,Department of Mathematical Sciences,
 University of Wisconsin--Milwaukee,\\
 Milwaukee, WI 53211, USA\par
 \vspace{0.25em}
 \textsuperscript{3}\,General Education College (Department of Military and Physical Education),\\
 Jinhua University of Vocational Technology, Jinhua 321016, China\par
 \vspace{0.65em}
 \renewcommand{\arraystretch}{1.12}%
 \begin{tabular}{@{}l@{\enspace}l@{\qquad}l@{\enspace}l@{}}
 \textit{J. Chen} &
 \href{mailto:jcchen@zjnu.edu.cn}{\nolinkurl{jcchen@zjnu.edu.cn}} &
 \textit{D. Fan} &
 \href{mailto:fan@uwm.edu}{\nolinkurl{fan@uwm.edu}}\\
 \textit{S. Lin} &
 \href{mailto:linshengrui@zjnu.edu.cn}{\nolinkurl{linshengrui@zjnu.edu.cn}} &
 \textit{Z. Liu} &
 \href{mailto:zyliu0604@163.com}{\nolinkurl{zyliu0604@163.com}}
 \end{tabular}
 \end{minipage}%
}
\author{\authorblock}\date{}
\makeatletter
\def\@maketitle{%
 \begin{center}
 \linespread{1.1}\selectfont
 {\@title\par}%
 \ifx\@author\@empty\else\vskip1.5em{\large\@author\par}\fi
 \end{center}%
}
\makeatother
\begingroup
\hypersetup{urlcolor=black}
\maketitle
\renewcommand{\thefootnote}{\ensuremath{\ast}}%
\footnotetext[1]{Corresponding author.}
\endgroup
\vspace{0.45em}
\begin{center}
\begin{minipage}{15.2cm}\small
\textbf{Abstract}\quad
Let $n\ge2$. We show that the Lusin conjecture for spherical
Fourier integrals on $\R^n$ is equivalent to the uniform
weak-type estimate
\[
\sup_{J\ge1}
\|M_J\|_{L^2(\R^n)\to L^{2,\infty}(\R^n)}<\infty,
\]
where $M_J$ denotes the maximal operator over the radial grid
of mesh $2^{-J}$ on the unit annulus.
A corresponding characterization is established for a class
of radial weights on the Fourier side.
As an application, we obtain a double-logarithmic sufficient
condition for almost everywhere convergence, unconditionally
for $n=2$ and under two geometric hypotheses for $n\ge3$. 
\par\medskip
\noindent\textbf{Keywords}\quad Lusin conjecture, spherical Fourier integrals,
almost everywhere convergence, weak-type estimates,
maximal operators.
\par\noindent\textbf{2020 Mathematics Subject Classification}\quad 42B10, 42B25.
\end{minipage}
\end{center}

\section{Introduction}
Let $n\ge2$. For $f\in L^2(\R^n)$ and $R>0$, put
\[
 S_R f(x)=\int_{|\xi|\le R}\wh f(\xi)e^{2\pi\mathrm i x\cdot\xi}\,d\xi,
 \qquad S_* f(x)=\sup_{R>0}|S_R f(x)|.
\]
Here $\cF f=\wh f$ denotes the Plancherel extension of the Fourier transform with phase $e^{-2\pi\mathrm i x\cdot\xi}$. Since $\wh f$ is integrable on bounded sets, $S_R f(x)$ is jointly continuous in $(x,R)$, with $S_0 f=0$. In particular, rational radii suffice in the definition of $S_*$.

The higher-dimensional Lusin problem asks whether $S_R f\to f$ almost everywhere for every $f\in L^2(\R^n)$. For the one-dimensional theory see \cite{Car,Hunt,O}. Summability and localization for multiple Fourier series and integrals have been studied in \cite{bo,crv,CS,stein}. Carbery and Soria \cite{CS} established an $L^2$ localization principle. For convergence along selected radii and logarithmic conditions see \cite{Carb,CGMT}.
In the plane, Peng, Tang and Zheng \cite{P} obtained convergence through all real radii under the condition
\[
 \int_{\R^2}|\wh{\varphi f}(\xi)|^2
 (1+\log^+|\xi|)^{1+\delta}\,d\xi<\infty
 \qquad (\varphi\in C_c^\infty(\R^2))
\]
for some $\delta>0$, where $\log^+t=\max\{0,\log t\}$ for $t>0$ and $\log^+0=0$.

The proofs in \cite{Torus,P} use estimates for the maximum over a finite set of radii on the unit annulus. The question here is how much control of these maxima is necessary for almost everywhere convergence. In particular, a converse requires recovering a global estimate on a finite grid from information on a bounded spatial set.

Let $W:[0,\infty)\to[1,\infty)$ be nondecreasing and suppose that for some $C,d>0$,
\begin{equation}\label{growth}
 W(t)\le C W(s)(1+t/s)^{2d}\qquad(t\ge0,\ s\ge1).
\end{equation}
Let $X_W$ consist of the functions $g\in L^2(\R^n)$ for which
\[
 \|g\|_{X_W}^2=\int_{\R^n}|\wh g(\xi)|^2 W(|\xi|)\,d\xi<\infty .
\]
For each positive integer $J$ let $\D_J=2^{-J}\Z\cap[0,1]$. For $F\in L^2(\R^n)$ and $0\le u\le1$, set
\[
 P_u F=\cF^{-1}\big(\one_{\{1<|\xi|\le 1+u\}}\wh F\big),\qquad
 M_JF=\max_{u\in\D_J}|P_u F| .
\]
For a measurable function $v$ on a measurable set $E\subset\R^n$, write
$\|v\|_{2,\infty;E}=\sup_{\lambda>0}\lambda|\{x\in E:|v(x)|>\lambda\}|^{1/2}$.

\begin{thm}\label{criterion}
For fixed $n\ge2$ and $W$ as above, the following statements are equivalent.
\begin{enumerate}
\item[(i)] $S_R f\to f$ almost everywhere as $R\to\infty$ for every $f\in X_W$.
\item[(ii)] For every $f\in X_W$ and every unit cube $Q$, uniformly in $Q$,
$\|S_* f\|_{2,\infty;Q}\lesssim_{n,W}\|f\|_{X_W}$.
\item[(iii)] For every integer $J\ge1$,
$\|M_J\|_{L^2(\R^n)\to L^{2,\infty}(\R^n)}
 \lesssim_{n,W} W(2^J)^{1/2}$.
\end{enumerate}
In (i) one may equivalently require convergence for every $f\in L^2(\R^n)$ such that $\varphi f\in X_W$ for all $\varphi\in C_c^\infty(\R^n)$.
Statements (ii) and (iii) remain equivalent when both weak norms are replaced by strong $L^2$ norms.
\end{thm}

In particular, taking $W\equiv1$, the Lusin problem is equivalent to
\[
 \sup_{J\ge1}\|M_J\|_{L^2(\R^n)\to L^{2,\infty}(\R^n)}<\infty .
\]
Theorem~\ref{criterion} requires no estimate for spherical caps or tubes.
The proof uses random translates to obtain a local weak type inequality. A common family of Fourier multipliers then controls the contributions from outside the enlarged cubes.

For the application to logarithmic regularity put, for $t\ge0$,
\[
 L_1(t)=1+\log(1+t),\quad L_{j+1}(t)=1+\log L_j(t)\ (j=1,2),\quad
 w(t)=L_2(t)^4L_3(t)^{3/2}.
\]
For integers $j\ge0$, also set $\ell_j=1+\log(1+j)$.
Both $w$ and $L_2^\beta$ for $\beta\ge0$ satisfy \eqref{growth}, as follows by iterating the inequality $L_1(t)\le L_1(s)+\log(t/s)$ for $t\ge s\ge1$.

For the next corollary, let $n\ge2$,
$p=2n/(n-1)$, and $q=2^{k/2}$, where
$1\le k\le J$ are integers.
The geometric hypothesis $(G_n)$ consists of the
following two estimates from~\cite[(2.1.1) and (2.1.2)]{Torus}.
Let $\Theta_{r,q}$ be the family of caps of radial
thickness comparable to $q^{-2}$ and angular aperture
comparable to $q^{-1}$ about the sphere of radius
$r\in[1,2]$, with centers given by a maximal
$q^{-1}$-separated net on $\mathbb S^{n-1}$.
For functions $u_\theta\in L^p(\R^n)$ whose Fourier
supports lie in fixed dilates of the corresponding caps,
\[
\left\|\sum_{\theta\in\Theta_{r,q}}u_\theta\right\|_p
\lesssim (1+J)^{5/p}
\left\|\left(\sum_{\theta\in\Theta_{r,q}}
|u_\theta|^2\right)^{1/2}\right\|_p .
\]

For $b>0$, let $\mathcal T_{q,b}$ consist of all
rectangular boxes of length $bq^2$ and transverse
side lengths $bq$ in $\R^n$. Set
\[
\mathcal N_{q,b}h(x)=
\sup_{\substack{T\in\mathcal T_{q,b}\\ x\in T}}
\frac{1}{|T|}\int_T |h(y)|\,dy .
\]
For every $h\in L^n(\R^n)$,
\[
\|\mathcal N_{q,b}h\|_n
\lesssim (1+J)^2\|h\|_n .
\]
The constants are uniform in $J,k,r,b$ and the choice
of the separated net. Both estimates hold in dimension
two; see~\cite[Section~2.1]{Torus} and~\cite{OAI,Temur}. 

\begin{cor}\label{target}
Let $n\ge2$. Assume $(G_n)$ if $n\ge3$. For $x_0\in\R^n$, $T>0$ and $f\in L^2(\R^n)$,
\begin{equation}\label{finaleq}
 \int_{B(x_0,T)}|S_*f(x)|^2\,dx
 \lesssim_n \int_{\R^n}|\wh f(\xi)|^2w(T|\xi|)\,d\xi .
\end{equation}
For $n\ge3$, the implicit constant may also depend on the constants in $(G_n)$.
If $f\in X_w$, or more generally if $\varphi f\in X_w$ for every $\varphi\in C_c^\infty(\R^n)$, then
$S_R f(x)\to f(x)$ almost everywhere as $R\to\infty$ through all positive real values.
\end{cor}

Since $w(t)\lesssim_\alpha L_2(t)^{2\alpha}$ for every $\alpha>2$, it suffices to assume, for some fixed $\alpha>2$, that
\[
 \int_{\R^n}|\wh{\varphi f}(\xi)|^2 L_2(|\xi|)^{2\alpha}\,d\xi<\infty
 \qquad(\varphi\in C_c^\infty(\R^n)).
\]
In terms of a pure double-logarithmic weight $L_2^\beta$ with $\beta=2\alpha$, the sufficient range is therefore $\beta>4$. The weight $w$ grows more slowly than every positive power of $L_1$. Thus Corollary~\ref{target} improves the planar condition of \cite{P}. The pure double-logarithmic endpoint $\alpha=2$ does not follow from this estimate.

Section~\ref{aux} proves Theorem~\ref{criterion}. Section~\ref{examples} gives the double-logarithmic estimate, a criterion in terms of shell energies and a comparison of the localized spaces.

Throughout, $\N=\{1,2,\ldots\}$. We write $B(x,r)$ for the
Euclidean ball with center $x$ and radius $r$, and $cB$ for
the concentric ball with radius $c$ times that of $B$.
For a measurable set $E$, $|E|$ denotes its Lebesgue measure
and $\one_E$ its characteristic function.
We write $\cF f=\wh f$ and use $\cF^{-1}$ for the inverse
Fourier transform. Unless otherwise specified,
$\|\cdot\|_p=\|\cdot\|_{L^p(\R^n)}$.
All logarithms are natural.
For nonnegative quantities $A$ and $B$, $A\lesssim B$
means $A\le CB$ for some constant $C>0$, and
$A\asymp B$ means $A\lesssim B\lesssim A$.
The implicit constants are independent of the truncation
radii and grid scales. They may depend on $n$, the fixed
weight $W$ in weighted estimates, and the constants in
$(G_n)$ whenever these hypotheses are assumed.
Other dependence is indicated by subscripts.

\section{Proof of Theorem~\ref{criterion}}\label{aux}
The next two lemmas quantify the passage to real radii in \cite[Section~5]{P}. For an interval $I$ and a family $a=(a_t)_{t\in I}$, put
\[
 V_I^1(a)=\sup_{t_0<\cdots<t_b,\ t_i\in I}
       \sum_{i=1}^b|a_{t_i}-a_{t_{i-1}}|,
\]
where the supremum runs over finite increasing sequences. For the family $S_\cdot f(x)=(S_Rf(x))_{R\ge0}$, we write $V_I^1(S_\cdot f)(x)$ for its variation on $I\subset[0,\infty)$.

\begin{lem}\label{unitvar}
Let $x_0\in\R^n$, $T,h>0$, $B=B(x_0,T)$ and $f\in L^2(\R^n)$. Then
\[
 \sum_{k=0}^\infty\int_B
 [V^1_{[kh,(k+1)h]}(S_\cdot f)(x)]^2\,dx
 \le 4n^{3/2}Th\|f\|_2^2 .
\]
\end{lem}
\begin{proof}
By translation take $x_0=0$. Partition frequency space into $2n$ pieces according to the coordinate of largest modulus and its sign, resolving ties by the least index. On each piece use the signed axis as the last coordinate and write $\xi=(\eta,s)$, $x=(y,t)$. The restriction $G$ of $\wh f$ to this piece, extended by zero, is supported where $s\ge|\xi|/\sqrt n$.
For $|\eta|<r$ let $s_r=(r^2-|\eta|^2)^{1/2}$. For almost every $r>0$ put
\[
 A_r(y,t)=\int_{|\eta|<r}G(\eta,s_r)
 e^{2\pi\mathrm i(y\cdot\eta+ts_r)}\frac r{s_r}\,d\eta .
\]
Since $ds=(r/s_r)\,dr$, the contribution to $S_bf-S_af$ is $\int_a^b A_r\,dr$. Absolute integrability on bounded frequency sets justifies the substitution. For fixed $t$, Plancherel in $y$ gives
\[
 \int_0^\infty\int_{\R^{n-1}}|A_r(y,t)|^2\,dy\,dr
 =\int_{s>0}|G(\eta,s)|^2\frac{|(\eta,s)|}{s}\,d\eta\,ds
 \le\sqrt n\|G\|_2^2 .
\]
Write $I_k=[kh,(k+1)h]$ and $H_R=\int_0^R A_r\,dr$. Since $V^1_{I_k}(H)\le\int_{I_k}|A_r|\,dr$, Cauchy--Schwarz gives
\[
 \sum_{k\ge0}\int_B [V^1_{I_k}(H)]^2
 \le h\int_{-T}^T\int_0^\infty\int_{\R^{n-1}}
 |A_r(y,t)|^2\,dy\,dr\,dt
 \le 2Th\sqrt n\,\|G\|_2^2 .
\] Cauchy--Schwarz over the $2n$ pieces and orthogonality prove the assertion.
\end{proof}

\begin{lem}\label{farinput}
Let $B$ be a unit ball and suppose $g\in L^2(\R^n)$ vanishes almost everywhere on $\{x:\dist(x,B)<1\}$. Then
\[
 \sum_{k=0}^\infty\int_B\sup_{k\le R\le k+1}|S_R g(x)|^2\,dx
 \lesssim_n\|g\|_2^2 .
\]
In particular, $S_R g\to0$ almost everywhere on $B$.
\end{lem}
\begin{proof}
Choose $\psi\in C_c^\infty(B(0,1))$ with $\psi(0)=1$ and put
\[
 b_k=\one_{\{|\xi|\le k\}},\qquad d_k=b_k-\wh\psi*b_k,\qquad
 D_k g=\cF^{-1}(d_k\wh g).
\]
The kernel of $S_k-D_k$ is $\psi\,\cF^{-1}b_k$, so $S_k g=D_k g$ on $B$.
Since $\int\wh\psi=1$, for each $N>0$,
\[
 |d_k(\xi)|\le\int_{|\eta|\ge||\xi|-k|}|\wh\psi(\eta)|\,d\eta
 \lesssim_N (1+||\xi|-k|)^{-N}.
\]
Thus $\sup_\xi\sum_{k\ge0}|d_k(\xi)|^2<\infty$, and Plancherel yields
\begin{equation}\label{errorsum}
 \sum_{k\ge0}\|D_k g\|_2^2\lesssim_n\|g\|_2^2 .
\end{equation}
On $B$,
\[
 \sup_{k\le R\le k+1}|S_R g|
 \le |D_k g|+V^1_{[k,k+1]}(S_\cdot g).
\]
The estimate follows from \eqref{errorsum} and Lemma~\ref{unitvar} with $T=h=1$. Tonelli's theorem gives the asserted limit. The same argument works on any bounded set, with a constant depending on its diameter.
\end{proof}

For later use let $m\ge0$ be an integer, $N=2^m$ and
\[
 A_m=\{\xi:N<|\xi|\le2N\},\quad E_m=\int_{A_m}|\wh f(\xi)|^2\,d\xi,\quad
 B_m f=\max_{k\in[N,2N]\cap\Z}|S_k f-S_N f|.
\]
Choose a smooth cutoff $0\le\zeta\le1$ equal to one on the unit ball and supported in the ball of radius two. Put $Z_m f=\cF^{-1}(\zeta(2^{-m}\cdot)\wh f)$.
Schwartz decay gives $\sup_m|Z_m f|\lesssim_n \mathcal M_{\rm HL}f$, where $\mathcal M_{\rm HL}$ is the Hardy--Littlewood maximal operator. Moreover $Z_m f\to f$ at Lebesgue points. Since
\[
 \sum_{m\ge0}\|S_{2^m}f-Z_m f\|_2^2\le\sum_{m\ge0}E_m\le\|f\|_2^2,
\]
it follows for every $f\in L^2(\R^n)$ that
\[
 \Big\|\sup_{m\ge0}|S_{2^m}f|\Big\|_2\lesssim_n\|f\|_2,
 \qquad S_{2^m}f\longrightarrow f\quad\text{a.e.}
\]

Let $U_k f=V^1_{[k,k+1]}(S_\cdot f)$. For $2^m\le R<2^{m+1}$ and $k=\lfloor R\rfloor$,
\[
 |S_R f-f|\le |S_{2^m} f-f|+B_m f+U_k f .
\]
By Lemma~\ref{unitvar}, $\sum_{k\ge0}|U_k f|^2<\infty$ almost everywhere on every unit ball.
Thus $B_m f\to0$ almost everywhere implies convergence through all real radii. Moreover,
\begin{equation}\label{split}
 S_* f\le \sup_{m\ge0}|S_{2^m}f|+\sup_{m\ge0} B_m f
       +\Big(\sum_{k\ge0}|U_k f|^2\Big)^{1/2}.
\end{equation}
Here the last term also controls $0<R<1$.

\begin{proof}[\textbf{Proof of Theorem~\ref{criterion}}]
Assume (iii) and let $f\in X_W$. For $m\ge1$ set
\[
 \wh F(\eta)=N^n\wh f(N\eta)\one_{\{1<|\eta|\le2\}},\qquad N=2^m .
\]
Since $P_u F(Nx)=S_{N(1+u)}f(x)-S_N f(x)$ and $N\D_m=\{0,\ldots,N\}$,
\begin{equation}\label{scale}
 B_m f(x)=M_m F(Nx),\qquad \|F\|_2^2=N^n E_m .
\end{equation}
It follows that
$\|B_m f\|_{2,\infty;\R^n}^2\lesssim W(2^m)E_m$, including $m=0$ by Plancherel. Hence
\[
 \lambda^2\big|\{x:\sup_{m\ge m_0}B_m f(x)>\lambda\}\big|
 \lesssim\sum_{m\ge m_0}W(2^m)E_m .
\]
Letting $m_0\to\infty$ and taking countably many positive thresholds gives $B_m f\to0$ almost everywhere. Taking $m_0=0$ controls the middle term of \eqref{split}. The other terms satisfy, uniformly in the unit cube $Q$,
\[
 \Big\|\sup_m|S_{2^m}f|\Big\|_{L^2(Q)}^2
 +\sum_{k\ge0}\|U_k f\|_{L^2(Q)}^2\lesssim_n\|f\|_2^2
\]
by the dyadic estimate and Lemma~\ref{unitvar} on a ball of radius $\sqrt n$ containing $Q$. This proves (ii).

The bound for $|S_R f-f|$ preceding \eqref{split} proves (i). On a unit ball $B$ take $\varphi_B\in C_c^\infty(\R^n)$ equal to one on $2B$.
Apply (i) to $\varphi_B f$ and Lemma~\ref{farinput} to $(1-\varphi_B)f$.
A countable covering proves the localized assertion.
Under the strong form of (iii), \eqref{scale} gives
$\sum_m\|B_m f\|_2^2\lesssim\sum_m W(2^m)E_m\le\|f\|_{X_W}^2$.
This proves the strong form of (ii) by \eqref{split}.

Assume (i) and take $Q=[0,1)^n$. For $0<\delta<1$ there exists $C_\delta$ such that
\begin{equation}\label{baire}
 |\{x\in Q:S_* f(x)>C_\delta\|f\|_{X_W}\}|\le\delta
 \qquad (f\in X_W).
\end{equation}
Indeed $S_*f$ is finite almost everywhere by (i) and continuity on bounded intervals. The sets
\[
 \mathscr E_j=\{f\in X_W:|\{x\in Q:S_*f(x)>j\}|\le\delta/2\},
 \qquad j\in\N,
\]
cover the Hilbert space $X_W$. For each fixed radius,
\[
 \|S_R(f-g)\|_\infty\le |B(0,R)|^{1/2}\|f-g\|_{X_W}.
\] Lower semicontinuity of the supremum and Fatou's lemma show that each $\mathscr E_j$ is closed.
By Baire's theorem some $\mathscr E_j$ contains an open ball $B_{X_W}(f_0,a)$ in $X_W$.
For $\|h\|_{X_W}\le a/2$ use $S_*h\le S_*(f_0+h)+S_*f_0$ and then homogeneity to obtain \eqref{baire} with $C_\delta=4j/a$.

Fix $\lambda>0$ and set $E=\{x\in Q:S_*f(x)>\lambda\}$, $\sigma=|E|>0$.
Take $M=\lceil |\Omega|/\sigma\rceil$ independent random translations $y_i$ uniformly distributed on $\Omega=[-1,1]^n$, and independent random signs $\varepsilon_i$, also independent of the translations. Put
\[
 F(x)=\sum_{i=1}^M\varepsilon_i f(x-y_i).
\]
For $x\in Q$ the inclusion $x-E\subset\Omega$ shows that the probability of at least one hit $x-y_i\in E$ is
$1-(1-\sigma/|\Omega|)^M\ge1-e^{-1}$.
Given such translations, choose the first such $i$ and the first radius in a fixed enumeration of the positive rationals with $|S_Rf(x-y_i)|>\lambda$. Conditionally on the other signs, at least one choice of $\varepsilon_i$ gives $|S_RF(x)|>\lambda$, since $\max(|a+b|,|a-b|)\ge|b|$. The chosen index and radius are measurable and independent of the signs. Integrating in $x$ and averaging over the translations and signs gives, with $c=(1-e^{-1})/2$,
\[
 \mathbb E|\{x\in Q:S_*F(x)>\lambda\}|\ge c,\qquad
 \mathbb E\|F\|_{X_W}^2=M\|f\|_{X_W}^2 .
\]
The second identity uses translation invariance of the $X_W$ norm and $\mathbb E(\varepsilon_i\varepsilon_j)=0$ for $i\ne j$. Use \eqref{baire} with $\delta=c/2$ on the event $C_\delta\|F\|_{X_W}\le\lambda$ and the bound $|Q|=1$ otherwise. Chebyshev's inequality gives
\[
 c\le\delta+C_\delta^2 M\lambda^{-2}\|f\|_{X_W}^2 .
\]
Since $M\sigma\le |\Omega|+1$, this proves $\lambda^2\sigma\lesssim_{n,W}\|f\|_{X_W}^2$. Translation and rotation invariance give (ii) on every unit cube.

Assume (ii). Let $N=2^J$. For $F\in L^2(\R^n)$ set
$\wh g(\xi)=N^{-n}\wh F(\xi/N)\one_{\{N<|\xi|\le2N\}}$.
Then $S_k g(x)=P_{k/N-1}F(Nx)$ for $N\le k\le2N$ and
$\|g\|_2\le N^{-n/2}\|F\|_2$. In particular,
\[
 \|M_J F\|_{2,\infty;\R^n}^2
 = N^n\left\|\max_{k\in[N,2N]\cap\Z}|S_k g|\right\|_{2,\infty;\R^n}^2 .
\]
Thus it suffices to prove
\[
 \left\|\max_{k\in[N,2N]\cap\Z}|S_k g|\right\|_{2,\infty;\R^n}^2
 \lesssim W(N)\|g\|_2^2
\]
for $\wh g$ supported in $N<|\xi|\le2N$.
Tile space by unit cubes and take translates $\chi_Q$ of a fixed smooth compactly supported function equal to one within distance one of the corresponding cube. Their supports have bounded overlap. For an integer $a>d$ and multi-indices $\gamma\in\Z_{\ge0}^n$, \eqref{growth} yields
\[
 W(|\xi|)\lesssim W(N)\sum_{|\gamma|\le a}N^{-2|\gamma|}|\xi^\gamma|^2 .
\]
By Plancherel, the product rule and $\supp\wh g\subset\{|\xi|\le2N\}$,
\begin{align*}
 \sum_Q\|\chi_Qg\|_{X_W}^2
 &\lesssim W(N)\sum_Q\sum_{|\gamma|\le a}N^{-2|\gamma|}
                    \|\partial^\gamma(\chi_Qg)\|_2^2\\
 &\lesssim W(N)\sum_{|\gamma|\le a}N^{-2|\gamma|}\|\partial^\gamma g\|_2^2
 \lesssim W(N)\|g\|_2^2 .
\end{align*}
Applying (ii) on each cube gives
\[
 \lambda^2\sum_Q|\{x\in Q:S_*(\chi_Q g)(x)>\lambda\}|
 \lesssim\sum_Q\|\chi_Q g\|_{X_W}^2
 \lesssim W(N)\|g\|_2^2 .
\]
For the remaining terms use the same $D_k$ as in Lemma~\ref{farinput}. On $Q$,
$S_k((1-\chi_Q)g)=D_k g-D_k(\chi_Qg)$, so
\[
 \sum_Q\int_Q\sup_{k\in\N}|S_k((1-\chi_Q)g)|^2
 \le 2\sum_k\|D_kg\|_2^2+2\sum_Q\sum_k\|D_k(\chi_Qg)\|_2^2
 \lesssim\|g\|_2^2
\]
by disjointness of the cubes, \eqref{errorsum} and bounded overlap of the supports of $\chi_Q$. Chebyshev's inequality for this term and the preceding distribution estimate at threshold $\lambda/2$ prove (iii). For the strong version add the local squared integrals instead.

Finally, by \eqref{growth} and monotonicity,
\[
 W(|\xi|)^{1/2}\lesssim_W W(|\eta|)^{1/2}(1+|\xi-\eta|)^d .
\]
For $|\eta|<1$ take $s=1$ and use $W\ge1$. Young's inequality gives
\[
 \|\varphi f\|_{X_W}\lesssim_W
 \|(1+|\cdot|)^d\wh\varphi\|_{L^1(\R^n)}\|f\|_{X_W}
 \qquad(\varphi\in C_c^\infty(\R^n)).
\] Thus the local version of (i) implies (i), and the converse follows from Lemma~\ref{farinput}.
\end{proof}

\section{Sufficient conditions for almost everywhere convergence}\label{examples}
\begin{proof}[\textbf{Proof of Corollary~\ref{target}}]
For $J\in\N$ and $F\in L^2(\R^n)$, the finite-grid estimate of \cite[Theorem~1.3]{Torus} reads
\[
 \|M_J F\|_{L^2(\R^n)}
 \lesssim_n \ell_J^2[\log(2\ell_J)]^{3/4}\|F\|_{L^2(\R^n)}.
\]
This estimate holds on $\R^n$ before the passage to Fourier series.
In dimension two $(G_2)$ holds by \cite[Lemma~2.1]{Torus}. For $n\ge3$ the inputs in \cite[(2.1.1) and (2.1.2)]{Torus} are the reverse square function bound at $p=2n/(n-1)$ and the $L^n$ tube maximal bound. The former uses \cite[Theorem~2]{Temur} under the local smoothing and auxiliary energy hypotheses stated there, and the latter uses \cite[(9.7)]{OAI}. The implicit constant may depend on both bounds.

Since $\ell_J^4[\log(2\ell_J)]^{3/2}\asymp w(2^J)$, the strong form of Theorem~\ref{criterion} gives the bound on unit cubes and hence on unit balls. Applying the grid estimate directly in \eqref{scale} gives, with the case $m=0$ following by Plancherel,
\begin{equation}\label{annulus}
 \|B_m f\|_2^2\lesssim_n w(2^m)E_m .
\end{equation}
For $g(y)=f(x_0+Ty)$,
\[
 S_R g(y)=S_{R/T}f(x_0+Ty),\qquad
 |\wh g(\eta)|=T^{-n}|\wh f(\eta/T)|.
\]
The unit ball estimate therefore gives
\[
 \int_{B(x_0,T)}|S_* f|^2
 =T^n\int_{B(0,1)}|S_*g|^2
 \lesssim_n T^n\|g\|_{X_w}^2
 =\int_{\R^n}|\wh f(\xi)|^2w(T|\xi|)\,d\xi .
\]

For fixed $T>0$, \eqref{growth} implies $w(Tt)\asymp_T w(t)$. This proves \eqref{finaleq} whenever its right-hand side is finite. The convergence assertions follow from Theorem~\ref{criterion}. For any unit ball $B$ and the cutoff $\varphi_B$ used in Section~\ref{aux}, Lemma~\ref{farinput} also yields
\[
 \|S_* f\|_{L^2(B)}
 \lesssim_n \|\varphi_B f\|_{X_w}+\|(1-\varphi_B)f\|_2 .
\]
\end{proof}

By Theorem~\ref{criterion}, the assertion that $S_R f\to f$ almost everywhere as $R\to\infty$ for every $f\in X_{L_2^\beta}$ and every $\beta>2$ is equivalent to
\[
 \|M_J\|_{L^2(\R^n)\to L^{2,\infty}(\R^n)}
 \lesssim_{n,\varepsilon}\ell_J^{1+\varepsilon}
 \qquad(J\in\N,\ \varepsilon>0).
\]
Thus this equivalence identifies the finite-grid bound needed to reach the larger range $\beta>2$.

The next result uses only orthogonality and the estimates in Section~\ref{aux}. For each integer $m\ge0$, put $N=2^m$ and
\[
 e_{mk}=\int_{k<|\xi|\le k+1}|\wh f(\xi)|^2\,d\xi,
 \qquad k\in\{N,\ldots,2N-1\}.
\]
Then the annular energy defined in Section~\ref{aux} satisfies $E_m=\sum_{k=N}^{2N-1}e_{mk}$. When $E_m>0$, put
\[
 p_{mk}=\frac{e_{mk}}{E_m},\qquad
 \cH_m(\beta)=\sum_{k:p_{mk}>0}p_{mk}\big(1+\log(1/p_{mk})\big)^\beta,
 \quad\beta\ge0 .
\]

\begin{prop}\label{shell}
Let $n\ge2$, $f\in L^2(\R^n)$ and $\beta>2$.
Without any geometric hypothesis, $S_R f\to f$ almost everywhere as $R\to\infty$ provided that
$\sum_{m:E_m>0}E_m\cH_m(\beta)<\infty$.
In particular it suffices that
\[
 \cH_m(\beta)\le C\ell_m^\beta\quad(E_m>0),\qquad
 \int_{\R^n}|\wh f(\xi)|^2 L_2(|\xi|)^\beta\,d\xi<\infty .
\]
If, instead, each annulus contains at most $C(1+m)^a$ nonempty unit shells for fixed $C,a>0$, it suffices to assume the integral condition with $\beta=2$.
\end{prop}
\begin{proof}
Fix $m$ with $E_m>0$ (otherwise $B_m f=0$) and group the indices of positive mass into
\[
 I_j=\{k:p_{mk}>0,\ 2^j\le1+\log(1/p_{mk})<2^{j+1}\},\qquad j\ge0 .
\]
Since $\sum_kp_{mk}=1$, $\# I_j\le\exp(2^{j+1})$.
Keep the original order in each group. The intersection of any initial segment with $I_j$ is an initial segment of that group. For the orthogonal increments $F_k=(S_{k+1}-S_k)f$, the Rademacher--Menshov inequality \cite{Men,Rad} gives
\[
 \left\|\max_{l\in[N,2N]\cap\Z}\left|\sum_{k\in I_j,\ k<l}F_k\right|\right\|_2
 \lesssim 2^j\left(\sum_{k\in I_j}e_{mk}\right)^{1/2}.
\]
Indeed, after padding with zeros to a power of two, each initial segment is a union of at most one dyadic block of each length. The block sums at any fixed length are orthogonal.
The triangle inequality and Cauchy--Schwarz now give
\[
 \|B_m f\|_2^2\lesssim
 \left(\sum_{j\ge0}2^{-j(\beta-2)}\right)
 \sum_{j\ge0}2^{j\beta}\sum_{k\in I_j}e_{mk}
 \lesssim_\beta E_m \cH_m(\beta).
\]
If the number of nonempty shells is $K_m\le C(1+m)^a$, a single application to the entire ordered family gives
$\|B_m f\|_2^2\lesssim\log^2(2+K_m)E_m\lesssim_{a,C}\ell_m^2 E_m$.
Since $L_2(|\xi|)\asymp\ell_m$ on $A_m$, each stated condition gives
\[
 \int_{\R^n}\sum_{m\ge0}|B_m f(x)|^2\,dx
 =\sum_{m\ge0}\|B_m f\|_2^2<\infty .
\]
Hence $B_m f\to0$ almost everywhere, and Section~\ref{aux} gives convergence through all radii.
\end{proof}

Every shell may carry positive energy. For example, for fixed $\beta>2$ and $m\ge1$, assign mass $1-(1+m)^{-\beta}$ to one shell and distribute the rest equally among the other $2^m-1$ shells. The smaller shells contribute at most $(1+m)^{-\beta}[1+m\log 2+\beta\log(1+m)]^\beta$, so $\cH_m(\beta)=O_\beta(1)$. For equal masses on all shells, $\cH_m(\beta)=(1+m\log 2)^\beta$.
Under the assumptions of Corollary~\ref{target}, for each fixed $\beta>2$ one can choose the better estimate on each annulus separately. Combining \eqref{annulus} with Proposition~\ref{shell} gives the sufficient condition
\[
 \sum_{m:E_m>0} E_m\min\{w(2^m),\cH_m(\beta)\}<\infty .
\]
Each of these conditions may instead be imposed on every $\varphi f$, $\varphi\in C_c^\infty(\R^n)$, by Lemma~\ref{farinput}.

\begin{rem}
The distinction between the weights persists after smooth localization.
Choose $\psi\in C_c^\infty(\R^n)$ with $\int\psi\ne0$ and put
$\rho=\psi*\widetilde\psi$, where $\widetilde\psi(x)=\overline{\psi(-x)}$.
Then $\wh\rho=|\wh\psi|^2$ is nonnegative and bounded below by a positive constant near zero.
For $\omega=w$ or $\omega=L_2^4$ set
\[
 R_j=\exp(\exp(\exp(j^4))),\qquad
 a_j=j^{-2}\omega(R_j)^{-1/2},\qquad
 f_\omega(x)=\rho(x)\sum_{j\ge2}a_j e^{2\pi\mathrm i R_jx_1}.
\]
The series converges absolutely and uniformly. By \eqref{growth} and rapid decay of $\wh\rho$,
\[
 \|\rho\,e^{2\pi\mathrm i R_jx_1}\|_{X_\omega}
 \lesssim \omega(R_j)^{1/2},\qquad
 \|f_\omega\|_{X_\omega}\lesssim\sum_{j\ge2}j^{-2}<\infty .
\]
On the disjoint balls of a fixed sufficiently small radius about $R_j e_1$, where $e_1=(1,0,\ldots,0)$, the $j$th summand of $\wh f_\omega$ is at least $c a_j$ and the other summands are nonnegative. For any weight $W$ as in Theorem~\ref{criterion}, on these balls $W(|\xi|)\asymp_W W(R_j)$ by \eqref{growth}. Hence
\[
 \|f_\omega\|_{X_W}^2\gtrsim_W\sum_{j\ge2}j^{-4}\frac{W(R_j)}{\omega(R_j)} .
\]
Since $L_2(R_j)\asymp\exp(j^4)$ and $L_3(R_j)\asymp j^4$, it follows that
\[
 f_w\in X_w\setminus\bigcup_{\alpha>2}X_{L_2^{2\alpha}},
 \qquad f_{L_2^4}\in X_{L_2^4}\setminus X_w .
\]
In particular $f_w$ lies in no $X_{L_1^\varepsilon}$ with $\varepsilon>0$.
Multiplication by a smooth compactly supported function preserves these spaces, as proved in Theorem~\ref{criterion}. Conversely, a cutoff equal to one on $\supp\rho$ recovers $f_\omega$ itself.
Thus the localized spaces are also distinct. These examples do not imply divergence of the spherical partial integrals.
\end{rem}

\par\bigskip
\phantomsection\addcontentsline{toc}{section}{Acknowledgments and declaration of AI use}
\noindent{\bfseries Acknowledgments}\par\nobreak\smallskip
J.
Chen and D.
Fan were partially supported by the National Natural Science Foundation of China under Grant No.~12571109 (J.
Chen and D.
Fan) and Grant No.~12371105 (D.
Fan).
Additional support was provided by the National Key R\&D Program of China under Grant No.~2022YFA1005703.

\par\medskip
\noindent{\bfseries Declaration of AI use}\par\nobreak\smallskip
During the preparation of this manuscript, the authors used ChatGPT to assist with mathematical computations, checking of parts of the proofs, and language editing.
The authors take full responsibility for the mathematical arguments and the final content of the manuscript.

\end{document}